\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,longtable,calc}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The exact line-guarding bound for sufficiently large affine arrangements}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $M$ be a finite set of distinct real affine lines, at least two and not all parallel. Let $g(M)$ be the minimum number of affine point guards covering all lines and $w(M)$ the maximum number of distinct finite intersections on one member. We prove the exact inequality $g(M)\le w(M)$ for all sufficiently large $|M|$, with an absolute but unspecified threshold. A fractional bound holds for every admissible size. We also prove the integral inequality if there are at most three directions, if the largest parallel class has size $w(M)$, or if any of $4|M|\le9w(M)+5$, $|M|\le17$ and $|M|\le2w(M)+3$ holds. A necessary arithmetic inequality restricts remaining possible exceptions. The argument combines incidence bounds, bounded-rank hypergraph edge-colouring and exact repair using distinct reserved slopes. The unrestricted all-size integral conjecture remains unresolved.
\end{abstract}
\noindent\textbf{Theorem.} There exists an absolute integer $N$ such that for any admissible $M$ of size $n\ge N$, $g(M)\le w(M)$. The five integral conditions in the abstract each suffice independently of $N$. A fractional cover of weight at most $w(M)$ exists for all admissible $M$.
 
Brimkov's Conjecture 1~\cite[p.~20]{brimkov} asks for the integral inequality for every admissible size. Here a point guard covers every incident member. Parallel lines have no finite intersection and a concurrency counts only once on each incident member. A guard on one member alone can move to an intersection with another nonparallel member. No nonreal or nonaffine guard is allowed. The exact large-$n$ proof is by contradiction along a sequence of actual real arrangements; it provides no numerical value for $N$. The known pairing and singleton-direction cases and the dominant-class setting appear in Brimkov's paper, Fact 3 and Theorem 4, and are distinguished from the contribution here. Other estimates in the source are not used.
 
\section{Preliminaries}\label{preliminaries}

Write A for a largest parallel class, a for its size, b for the second
largest class size and \(m=n-a\). Every outsider (member outside A)
meets all a lines of A at distinct points, so \(a\le w\). The concurrent
case has g=w=1. If \(n\le 2w\), list members in consecutive parallel
classes and place the j-th in box j modulo w. Each box receives at most
two lines and no two of one class, since the largest class has size at
most w. One guard per nonempty box suffices, using the intersection for
a pair. A singleton can use any intersection on its line. Also, if some
class has size one, all intersections on its sole member cover M.

For three distinct classes of sizes a',b',c', choose affine coordinates
in which their lines are \(x\in X\), \(y\in Y\), \(x+y\in Z\),
respectively. This is possible by rescaling two independent linear forms
since the third has both coefficients nonzero. On x=min X the
intersections with the latter two classes require at least \(b'+c'-w\)
coincidences, each giving a distinct \(z\in Z\). On y=max Y at least
\(a'+c'-w\) coincidences occur. Every z in the first set is at most min
X+max Y and every z in the second is at least that value, so their
intersection has size at most one. Thus

\[
a'+b'+c'\le 2w+1.
\]

With just three classes the only case still needed is n=2w+1. Each size
is \(\le w\) by using a transversal, so \(b'+c'-w\ge 1\). Guard one
triple and apply the box construction to the remaining \(2(w-1)\) lines
of maximum class size \(\le w-1\). An empty remainder requires no
guards. Two classes already have \(n\le 2w\).

Rotate to avoid vertical members and dualize y=tx+z to (t,z). A finite
guard (u,v) covers exactly the dual points on \(z=v-ut\). Thus only
nonvertical dual lines are allowed, and a parallel class is a vertical
column. This proves the stated equivalence with set cover.

Give every finite intersection P of multiplicity k(P) weight
\((k(P)-1)/m\). On a line in a class of size p the sum is
\((n-p)/m\ge 1\) by counting its nonparallel partners. Write d(L) for
the number of finite intersections on L, B for the number of finite
intersections off every A-line, and F for total weight. Counting
incidences with outsiders gives

\[
mF=\sum_{L\text{ outside }A}d(L)-B\le mw-B.\tag{1}
\]

Indeed, on A exactly one of the k(P) lines is in A, whereas off A all
k(P) are outsiders. This proves the fractional claim. A second identity
is

\[
mF=am+\sum_{P\text{ off }A}(k(P)-1).\tag{2}
\]

by counting each outsider's meeting with each A-line once.

\section{Inputs and conventions}\label{inputs-and-conventions}

We use two standard theorems.

\begin{itemize}
\item
  Szemerédi--Trotter~\cite{st}. For at most n real planar points and \(j\ge 2\),
  the number of lines with \(\ge j\) points is at most
  \(C(n^2/j^3+n/j)\), with an absolute constant C. Consequently for any
  fixed \(K\ge 2\) and \(0<\eta \le 1\), the sum of \(r(r-1)\) over
  spanned lines of sizes \(K\le r\le \eta n\) is at most

  \[
  C_0(n^2/K+\eta n^2).\tag{3}
  \]

  Indeed sum over \(j=K,2K,4K,\ldots\) up to \(\eta n\), bounding each
  bin by \(4j^2\) times the rich-line bound, and sum the two geometric
  series. This also holds with integer upper limit \(h\le n\) replacing
  \(\eta n\) and \(\eta =h/n\).
\item
  Kahn's bounded-rank edge-colouring theorem~\cite{kahn}. For hypergraphs of fixed
  bounded maximum edge size, maximum degree D tending to infinity, and
  maximum pair codegree o(D), there is a proper edge colouring with
  q=(1+o(1))D colours. This is the ordinary-colouring consequence of J.
  Kahn, \emph{Asymptotically good list-colorings}, JCTA 73 (1996),
  1--59, DOI 10.1006/jcta.1996.0001. For repeated edges, add a distinct
  private degree-one vertex to each copy to make all edges different.
  This raises rank by one and the new codegrees are \(\le 1\). Restrict
  the colouring to the original edges.
\end{itemize}

Each colour is a matching. For any specified set of vertices of degree
D, a uniform random colour misses each with probability \(1-D/q=o(1)\).
The expected number of edges of that colour is the total number of edges
divided by q. No independence of these events is needed.

Suppose there is an unbounded sequence of counterexamples, taking
\(n\to \infty\). They are nonconcurrent and \(n>2w\). Pass to
subsequences so w/n, a/n and b/n have limits. We write o(n) along these
sequences. In fact \(w=\Omega (n)\). Otherwise along a subsequence
w=o(n). In the dual every point is on at most w+1 spanned lines,
allowing for its vertical. Each spanned line has at most w+1 points, by
joining an outside point to each of them (the dual set is noncollinear).
Spanned lines of size \textless K contribute \(\le Kn(w+1)\) ordered
pairs. Larger ones contribute \(\le C_0(n^2/K+(w+1)n)\) by (3). Choosing
fixed K large and then n large contradicts the \(n(n-1)\) ordered pairs.
This argument avoids any assumption about an affine form of a projective
degree bound.

\section{A linear gap between w and
a}\label{a-linear-gap-between-w-and-a}

Suppose \(w-a\ge \varepsilon n\) for a fixed \(\varepsilon >0\). We have
\(m>n/2\). The pair count \(\sum_P k(P)(k(P)-1)\le n(n-1)\)
and Cauchy--Schwarz in (2) give \(F\le a+n\sqrt{B}/m\). If
\(\sqrt{B}\le \varepsilon m/2\) then \(F\le w-\varepsilon n/2\).
Otherwise (1) gives \(F\le w-\varepsilon ^2m/4\). Thus
\(F\le w-\gamma n\) for fixed \(\gamma >0\), for example
\(\gamma =min(\varepsilon /2,\varepsilon ^2/8)\).

Fix an integer \(K\ge 2\) with \(1/K<\gamma /2\). Greedily guard any
intersection with \(\ge K\) as yet uncovered members until none remains.
This costs \(\le n/K\). If no line remains we are done. Restrict each
original intersection to its remaining members, retaining \(k(P)-1\)
copies of that edge where k(P) is its \textbf{original} multiplicity.
Drop empty edges. Each residual vertex has degree at least m by the
fractional count, and the total number of edges is \(\le mF\). The
original multiplicity of any point could be large even if its residual
size is small. To control pair codegrees, we take the following
additional step.

Guard every original intersection of multiplicity \(\ge n^{2/3}\) that
still has a remaining member, discarding all newly covered vertices.
This takes \(O(n^{2/3})=o(n)\) guards by the pair count. Delete those
vertices from every edge, dropping empty edges. Surviving vertices still
have degree \(\ge m\). Any distinct pair shares at most one original
point, whose multiplicity is now \(<n^{2/3}\) if either vertex
survived. Thus pair codegrees are o(m). Delete arbitrary excess
incidences at each vertex to leave exactly m, dropping new empty edges.
This cannot increase codegrees or rank. All nonempty edges still stand
for feasible guards.

If vertices remain, apply the colouring theorem with D=m. A random
colour costs in expectation \(\le mF/q\le F\) guards and misses o(n)
vertices in expectation. Pay one guard per missed vertex. Some colour
therefore suffices with total cost including the two preliminary steps
at most \(n/K+o(n)+F<w\). This rules out this subsequence.

\section{Near equality and two large parallel
classes}\label{near-equality-and-two-large-parallel-classes}

It remains that \(d=w-a=o(n)\), so \(a=\Omega (n)\). First suppose
\(a-b=o(n)\). Make A vertical, a class of size b horizontal. Let R be
the other \(r=n-a-b\) lines. Each \(L\in R\) contains at least
\(h=a+b-w=b-d\) grid points, because among the a+b intersections counted
with the two classes at most w are distinct. The grid points on L form a
strictly monotone matching or a strictly reverse-monotone matching of
ordered columns and rows.

In general an increasing matching of size t on ordered lists of lengths
u,v uses only pairs (i,j) with \(|i-j|\le max(u-t,v-t)\). The k-th
chosen indices are between k and \(k+u-t\), respectively k and
\(k+v-t\). For decreasing matchings reverse the second list. Here both
permitted strips together have size at most \(2a(2(a-h)+1)=o(n^2)\). If
\(r>0\) and I counts grid incidences of R, \(I\ge rh\). For
multiplicities z at occupied grid cells their sum of squares is
\(\le I+r(r-1)\), since two R-lines share at most one cell.
Cauchy--Schwarz yields

\[
I^2\le o(n^2)\cdot(I+r(r-1)).
\]

Since \(I\le ra\), this forces r=o(n), also true if R is empty. Now
\(s=n-2w\) is positive, \(\le r\) and o(n). Pick any s distinct R-lines.
On each successively select a grid point avoiding every previously used
column and row. After j picks at most 2j candidates are forbidden on the
new line, whereas \(h=\Omega (n)\). These s guards account for s
disjoint triples of members, allowing any incidental additional
coverage. After setting aside just those triples the \(2(w-s)\)
remaining members have largest class \(\le w-s\), since the other
classes have sizes \(\le r=o(n)\). Pair by boxes as before. This
contradicts the choice of the sequence.

\section{Near equality with a gap to the second
class}\label{near-equality-with-a-gap-to-the-second-class}

Now \(a-b=\Omega (n)\). We give details of the real geometry needed to
obtain a matching with enough spare A-lines.

\subsection{Directions and long lines}\label{directions-and-long-lines}

In the dual translate the first coordinate so A is t=0. For the m
outsiders use the new finite point set

\[
S=\{(1/t,z/t):(t,z)\text{ outside }A\}.
\]

Writing v for the intercept after translation, a permissible dual line
\(z=v-ut\) becomes \(Y=vX-u\). Its meeting (0,v) with the A-column is a
member precisely when v belongs to the set T of the a intercepts of A. A
guard with slope \(v\in T\) in these coordinates covers that A-member
and the outsiders on this line. Other finite slopes cover outsiders
only. Verticals are forbidden and their classes in S have size
\(\le b\). Each point of S lies on exactly a lines of slopes in T, and
at most d further \emph{nonvertical spanned} lines, since these are
additional distinct intersections on the corresponding member. Every
spanned line of S has size \(\le w+1\) if S is noncollinear, by the
outside-point argument, counting the vertical as well. If S is collinear
it lies on a nonvertical line because \(b<a<m\). One guard
there plus a guards on A suffice if \(d\ge 1\). If d=0 the line must
have slope in T and the same guard also hits one member of A. Thus we
can assume S noncollinear.

We claim that for some fixed \(\delta \in (0,1)\) and all sufficiently
large indices, no vertical has \(\ge (1-\delta )a\) points, and at most
one line of any kind has that many points. The vertical claim follows
from \(a-b=\Omega (n)\). If the second claim fails, pass to a further
subsequence with two distinct lines carrying (1+o(1))a points each,
using w+1=a+o(n) as the upper bound. Remove their common point if
present. Let their resulting lists have lengths u,v, both a+o(n). For
each point of the first list at most d+1 points of the second list give
a joining slope outside T, including vertical, because the point is off
the second supporting line. Thus at least \(uv-u(d+1)=a^2+o(n^2)\) pairs
have slope in T.

For a fixed slope in T these pairs form a matching. If the direction is
parallel to a supporting line it contributes no pairs, since the
possible common point was removed. Otherwise parallel projection between
the two lines is an invertible affine map on their real coordinates.
Thus the matching preserves or reverses order. Counting empty matchings
too, these a matchings have maximum possible size min(u,v)=a+o(n), and
their total deficit from this maximum is \(o(n^2)\). All but o(n) have
deficit o(n) uniformly (for example take a cutoff equal to the square
root of the total deficit plus one). By the strip observation of Section
4 all these large matchings together occupy only \(o(n^2)\) distinct
pairs. The exceptional matchings contribute \(o(n^2)\) more. No pair can
occur in two matchings. This contradicts the pair lower bound and proves
the claim.

If the unique line of size \(\ge (1-\delta )a\) exists, guard it. If its
slope belongs to T, set that label aside as used. Otherwise this costs
one extra guard and \(d\ge 1\), since it is nonvertical and spanned. In
either case exclude its points from later demands, keeping the
\textbf{original} S for all line sizes and counts.

\subsection{Bounded cells with spare
capacity}\label{bounded-cells-with-spare-capacity}

Choose \(c>0\) with \(a\ge cn\) for all sufficiently large
indices and a constant \(\rho =\delta c/4\). Fix also
\(\tau =\rho c/16\). For a fixed integer \(K\ge 2\), a cell is a
nonempty intersection of S with a line of slope in T. Give a cell of
size \(r\le K\) exactly r copies, and larger cells none. The degree of
each label \(v\in T\) is at most m since its cells partition S. At an
outsider point x the number of copies through it, before setting aside
any label, would without the cutoff be

\[
a+\text{number of neighbours of }x\text{ on slopes in }T,
\]

where neighbours are the other points of S. With the cutoff the exact
count is \(a+(m-1)-E(x)\), where E(x) comprises the number of neighbours
along all vertical or non-T lines and the sum of r (including x) over
incident T-lines of size \(r>K\). In particular,

\[
E(x)\le K(d+1)+\sum_{\substack{\ell\text{ through }x\\|\ell\cap S|>K}}|\ell\cap S|.\tag{4}
\]

Choose fixed \(\eta >0\) sufficiently small and K sufficiently large. By
(3), summing over all points x, the part of the sum in (4) with
\(K<r\le \eta n\) is at most \(2C_0(1/K+\eta )n^2\), using
\(r^2\le 2r(r-1)\). Choose these constants so this is less than
\(\tau \delta c\) \(n^2/8\). Thus at most \(\tau n/2\) points receive
more than \(\delta a/4\) from this part. There are \(O_\eta (1)\) lines
of size \(>\eta n\) by pair counting, and \(O_\eta (1)\) points on two
or more of them. Exclude both kinds of exceptional points from demand,
at most \(\tau n\) in total for large n.~Every still demanded point lies
on at most one such long line and that line has size \(<(1-\delta )a\)
by Section 5.1. Since K(d+1)=o(n), eventually \(\le \delta a/4\), we get
\(E(x)\le (1-\delta /2)a\). The count after dropping the possible used
label (losing \(\le K)\) is at least

\[
m-1+\delta a/2-K\ge m+\rho n.\tag{5}
\]

The exclusions concern demands only. Keeping all original sizes in the
weights ensures that excluding a point does not decrease another point's
count.

\subsection{Reserving labels and
rounding}\label{reserving-labels-and-rounding}

Independently reserve each unused label with probability \(\rho /4\).
With probability tending to one there are at least \(\rho cn/8=2\tau n\)
reserved labels by the variance bound for a binomial variable (at least
\(a-1\) labels are eligible). For a demanded point the expected number
of copies lost is \(\le (\rho /4)(a+m-1)\le \rho n/4\), since each other
point contributes to at most one cell through it. The variance is at
most Kn, since the weights per label are \(\le K\) and their sum
\(\le n\). By Chebyshev the probability of losing more than \(\rho n\)
is O(1/n), so the expected number of such points is O(1). By Markov we
can fix a reservation with the stated label count and \(\le \tau n/4\)
such points. Exclude these points from demand too. Now (5) leaves degree
\(\ge m\) for every demanded point.

For every remaining label and every cell of that slope of original size
\(r\le K\), take r edges each consisting of the label together with all
still demanded points in the cell. Empty point parts can be discarded.
Each pair of distinct points is together in at most K edges because it
determines its line. Each point-label pair is together in at most K
edges by uniqueness of the parallel through the point. Distinct labels
never share an edge. Label degrees are \(\le m\). Delete excess point
incidences until each demanded point has degree m, discarding edges with
no point left, and \textbf{keep the label on each surviving edge}. Now
rank is \(\le K+1\). If there is demand, apply the colouring theorem
with D=m. Some colour misses o(n) demanded points. If demand is empty
take the empty matching.

Each selected edge uses its label for a guard meeting all its listed
outsiders, with no repeated label. At most
\(\tau n+\tau n/4+o(n)<2\tau n\) outsiders still need attention,
counting every excluded point except those already guarded on the unique
large line. Assign each of them a distinct reserved label and guard its
line of that slope, thereby covering the outsider and the corresponding
A-member. Give every remaining unused A-member one guard. The total is
at most a plus the possible single extra guard from Section 5.1, which
is \(\le w\). This is the last contradiction.

All subsequential cases are exhausted. Thus the sizes of
counterexamples, if any, are bounded. No computational assumption enters
this proof.

\section{Explicit finite complements}\label{explicit-finite-complements}

For every n we also have \(g\le w\) if a=w, or if \(4n\le 9w+5\). In
particular the latter includes \(n\le 2w+2\) when \(w\ge 3\). The
smaller w cases for \(n\le 2w+2\) are covered below.

Assume n=2w+s with \(s\ge 1\), no singleton class. If a=w, use S from
Section 5.1 with d=0. It has m=w+s points. Collinearity gives a guard on
a slope in T (vertical is impossible since \(m>a\)) and \(a-1\)
more guards suffice. Otherwise the only directions are T and vertical.
By Ungar's direction theorem~\cite{ungar}, \(m-1\le a+1\), so \(s\le 2\). The cited
theorem for noncollinear sets gives at least \(2\lfloor m/2\rfloor\)
directions for \(m\ge 4\), and the bound also holds for m=3.

For s=1, any A-line has at most w intersections with m=w+1 outsiders, so
two outsiders meet on it. Take that guard, then assign the remaining
\(a-1\) outsiders to the remaining \(a-1\) A-lines bijectively. For s=2,
if any A-line has three outsiders meeting together, the same completion
works. Otherwise on each A-line at least two disjoint outsider pairs
coincide, since m=a+2 and there are at most a cells. We need two
disjoint pairs on different A-lines, then finish by the bijection. Here
\(a\ge 4\) because for \(a\le 3\), partitioning a+2 outsiders into
classes of size between 2 and a would give at most two outside classes,
contradicting the three-class bound or \(n\le 2a\) in the two-class
case. Fix two disjoint pairs on one A-line. If no desired choice exists,
every pair on every other A-line meets both fixed pairs. There are only
four cross pairs, each possible on at most one A-line, but the other
A-lines require \(\ge 2(a-1)>4\). This proves the case a=w.

Henceforth \(a<w\). If \(w\le 2\) this forces a singleton, so take
\(w\ge 3\) and \(w\ge 4s-5\). Put \(C=w-s\), a positive integer. Call a
class large here if its size exceeds C. We aim to select s disjoint
triples of members concurrent at finite points, so the final class sizes
are \(\le C\). Each triple costs one guard, and 2C remaining members fit
in C boxes. We may ignore incidental coverage of extra members.

At least three large classes would imply \(3(C+1)\le 2w+1\) by Section
1, so \(w\le 3s-2\). With \(s\ge 1\), \(w\ge 3\) and \(w\ge 4s-5\) this
leaves (s,w)=(2,3),(2,4),(3,7). In each case every large class has size
C+1. For s=2 use \(a\le w-1\), and for (3,7) use the three-class bound.
If there are exactly three, take one triple among them by Section 1,
since \(2(C+1)>w\) in each case. This leaves no oversized class.
Four or more require (s,w)=(2,3), with four classes of two. Add the line
at infinity to these eight projective lines. Each intersection on it has
multiplicity three, so the dual Sylvester--Gallai theorem gives a finite
ordinary intersection (the lines are not all concurrent). A member
through it meets six outsiders in at most three places, forcing a point
of multiplicity at least four. Guard that point, removing one member of
each class. The remaining four fit in two boxes. This exceptional branch
is finished.

If there are one or two large classes, put \(d=w-a\ge 1\),
\(e=a-C=s-d>0\) and \(f=max(0,b-C)\le e\). Select f disjoint grid
triples between A, the second class and other members. When
\(f>0\) there are \(n-a-b\ge s\) outsiders to these two classes
and each sees \(\ge a+b-w\) grid points. We have

\[
a+b-w-(2f-1)=a-b+w-2s+1\ge0.
\]

by \(w\ge max(3,4s-5)\). Thus we can take any f distinct other members
and avoid the previously used rows and columns as in Section 4. Now only
A may still exceed C.

Extend to e disjoint triples each meeting A. If \(j<e\) have been
taken, there are \(m-2j\) outsiders left. If no pair meets on a
remaining A-line, each such outsider in the original dual is incident to
at most d+j+1 lines spanned by the remaining outsiders. They comprise at
most d nonvertical lines off A, at most j through used labels and at
most one vertical. This is \(\le s\). But

\[
m-2j\ge w+3d-s+2\ge3s.
\]

If noncollinear, Han's weak Dirac bound~\cite{han} gives at least
\(\lceil (m-2j)/3\rceil +1>s\) at one point, a contradiction. If
collinear they cannot lie on a vertical since every remaining outside
class has size \(\le C\), whereas \(m-2j>C\). A single guard thus covers
all remaining outsiders. With the j guards already used and one per
remaining A-line this costs \(\le a+1\le w\). Otherwise take the pair
and its A-line as the next triple. This ends the large-class stage.

Whenever all remaining classes are \(\le C\) after \(j<s\) triples,
let \(R=n-3j\ge 2(w-s)+3\). If no triple remains, every class of size p
must have \(R-p\le w\), by looking at any member of that class. At least
three classes remain since \(R>2C\). Thus \(R\ge 3(R-w)\), or
\(R\le 3w/2\), contradicting \(2(w-s)+3>3w/2\) by \(w\ge 4s-5\). This
supplies the rest of the triples and proves the finite assertions.

\textbf{References for Section 6.} P. Ungar, \emph{2N noncollinear
points determine at least 2N directions}, JCTA 33 (1982) 343--347. Z.
Han, \emph{A Note on the Weak Dirac Conjecture}, Electron. J. Combin. 24
(2017), P1.63, arXiv:1701.06266. Sylvester--Gallai is used in the usual
real projective dual form, available by taking an affine chart
containing all dual points.

\section{A necessary inequality and the range through
17}\label{a-necessary-inequality-and-the-range-through-17}

Assume \(g>w\). Let the h parallel class sizes be
\(p_1\ge \ldots \ge p_h\). By the preceding parts \(h\ge 4\),
\(2\le p_i\le w-1\), \(s=n-2w\ge 3\) and \(4s>w+5\). Let \(t_k\)
count finite points of multiplicity \(k\ge 2\) and put

\[
Q=\sum_i p_i^2,\quad X=\sum_i(p_i-2)^2=Q-4n+4h,\quad K=\min(h,s+1).
\]

No intersection can have \(k\ge s+2\), since one guard there would leave
at most \(2(w-1)\) members with class sizes \(\le w-1\), covered by
boxes. Thus \(k\le K\).

On a member L of a class of size p write o for the number of ordinary
intersections and t for the number of others. If t=0 then \(n-p\le w\)
and \(n\le 2w\). If \(o\ge p-1\), put guards at the t other
intersections, which already cover L. For \(p-1\) distinct ordinary
points, move the guard from that point along its other member to meet a
different parallel of L, one for each parallel. Keep guards at the
remaining ordinary points. This uses \(o+t\le w\) guards. Hence
\(o\le p-2\) everywhere, giving

\[
2t_2\le Q-2n-(n\bmod2).\tag{6}
\]

where Q has the parity of n.

Add the line at infinity. Melchior's inequality for a real nonpencil
projective arrangement gives

\[
t_2\ge3+n-2h+\sum_{k\ge4}(k-3)t_k.
\]

Indeed at infinity the multiplicities are \(p_i+1\), all at least three.
Recall the inequality follows by Euler's formula \(V-E+F=1\) and
\(3F\le 2E\) for the projective graph, with E the sum of intersection
multiplicities. There are no monogons or digons because the lines are
distinct, every line meets the others in at least two places, and two
lines meet only once.

Counting ordered nonparallel pairs gives

\[
\begin{aligned}n^2-Q&=\sum_k k(k-1)t_k\\&=2\sum_k k t_k-2t_2+\sum_{k\ge4}k(k-3)t_k\\&\le2nw+(K-2)t_2-K(3+n-2h).\end{aligned}
\]

Using (6) and rearranging gives the necessary condition

\[
K(X-6)\ge2(s-2)n+(K-2)(n\bmod2).\tag{7}
\]

In particular \(X\ge 6+n/2\) since \(K\le s+1\) and \(s\ge 3\). This
also excludes all arrangements with classes of size at most two.

Suppose now \(n\le 17\). Then \(w\le 6\), since \(w\ge 7\) would force
\(s\le 3\) and \(w\ge 4s-5\). Write \(x_i=p_i-2\), so
\(\sum x_i=n-2h\le n-8\). If \(w\le 5\) then \(x_i\le 2\) and
\(x_1+x_2+x_3\le 5\) by Section 1. At most two \(x_i\) equal 2, whence
\(X\le n-8+4=n-4<6+n/2\). We must have w=6 and \(n\in\{15,16,17\}\). Now
\(x_i\le 3\) and \(x_1+x_2+x_3\le 7\).

\begin{itemize}
\tightlist
\item
  For \(h\ge 5\) the sum of the \(x_i\) is at most \(n-10\). At n=15
  this gives \(X\le 3^2+2^2=13\) by concentrating up to the cap 3. At
  n=16,17 we have \(X\le 3(n-10)\), strictly less than
  \(6+2(s-2)n/(s+1)\) in both cases.
\item
  For h=4, \(X\le 21\). Indeed if \(x_2=3\) then \(x_3,x_4\le 1\).
  Otherwise \(X\le 9+4+4+4\) and the latter upper value 21 would require
  (3,2,2,2), whose sum 9 is possible only at n=17. At n=16 equation (7)
  requires \(X\ge 22\) and at n=17 it requires
  \(X\ge 6+2\cdot 3\cdot 17/4>31\), so the bound 21 suffices. At n=15
  the sum is 7. Without a 3, the maximum is \(2^2+2^2+2^2+1=13\), too
  small. The possibilities with a 3 correspond exactly to the class
  sizes (5,5,3,2), (5,4,4,2) and (5,4,3,3).
\end{itemize}

For these three possibilities take two different members of the third
class. Each has \(\ge 5+4-6=3\) grid points of the first two classes, so
take disjoint grid triples as in Section 4. The remaining nine members
have four nonempty classes of size at most three. If they have no
triple, each class has size at least \(9-6=3\), impossible with four
classes. A third triple leaves six members for three boxes. This proves
\(g\le w\) for \(n\le 17\). Together with Section 6 this proves
\(g\le w\) whenever \(n\le 2w+3\), since for s=3 either \(w\ge 7\) or
\(n\le 15\).

\section{Independent checks, corrections and formal scope}
Three separate exact solvers checked finite instances. The original C++ solver uses homogeneous intersection coordinates and inclusion--exclusion for ordered guard tuples; the dual solver recursively covers an outstanding point using collinearity. The third solver independently uses rational abscissas and breadth-first search over unions of site masks. The complete tables agree byte for byte across all three (924,043 bytes; archive SHA-256
\par\noindent\textnormal{4f9496a55fb17d8f8f01359875b1fbfdf}\allowbreak\textnormal{25aa8461cb0f165a4f6dd5b098fa023}).
\begin{center}
\begin{tabular}{lr}
\toprule
Realized test records & Count\\
\midrule
$4\times4$ masks, excluding empty and single-column masks & 65,475\\
Supplementary records (including 81 affine mates) &169\\
Total &65,644\\
$g>w$ &0\\
$g=w$ &2,737\\
Fractional certificate $F=w$ &2,397\\
$n>2w$ &131\\
$n>2w$, no singleton class &36\\
Of the 36, $a=w$ &10\\
Cases needing the two-pair fallback &0\\
\bottomrule
\end{tabular}
\end{center}
The $4\times4$ grid count is $2^{16}-1-4(2^4-1)$. The counts include transformed records, not isomorphism classes. All 131 records with $n>2w$ have independently reconstructed explicit optimal covers. The two-pair fallback is supported by the paper proof, not directly tested in these finite instances; these tests do not reach the asymptotic regime.
 
An independent partition generator and integer interval for $t_2$ reproduce the arithmetic tables through $n=30$ with the supplementary condition $n\le3w$ from Han on the noncollinear full dual (allowing one vertical). Successive counts are 4,144 using $s+1$, 3,439 using $\min(h,s+1)$, and 3,396 with parity in (7). The 43 parity exclusions are all odd $n$, first at $(19,7)$. Both final tables have SHA-256
\par\noindent\textnormal{30a92f88651168a766837a5a13dd016e5f}\allowbreak\textnormal{9811e043f80ef0ddc907f87930de24}.
\par\textbf{Correction to the original summary.} The raw arithmetic filters first retain three profiles at $(n,w)=(15,6)$: $(5,5,3,2)$, $(5,4,4,2)$, and $(5,4,3,3)$. Section 7 eliminates them geometrically; only thereafter is the first remaining pair $(18,7)$. These are necessary numerical conditions, not counterexamples or realizability certificates.
 
A separate H3 experiment uses 15 projective points: three coordinate axes and cyclic permutations of $(1,\pm\varphi,\pm(\varphi-1))$, with $\varphi^2=\varphi+1$. Exact quadratic-field computation and modular-10009 incidence checks agree, the latter an arithmetic cross-check only. The independent audit identified 31 blocks and 121 pencils, with each projective degree six. Among 106 external centres at most ten axes retain partners; after singleton deletion the largest cases give $(n,w,g)=(10,4,4)$, and the 15 deleted-axis centres give $(12,5,4)$. \textbf{Correction to the original implementation:} the original maximum over axes in code/h3.py includes some discarded axes. Taking the maximum only over retained axes is the correct operation; the prior independent recomputation changed zero of 121 answers. These experiments are distinct from the 65,644 records and neither correction changes the mathematical argument.
 
The original offline run was reproduced with Python 3.12.14, g++ 14.2.0, C++17 and Lean 4.19.0: eleven compared outputs and separate Lean transcript matched. Eight auxiliary Lean statements were checked by the prior reviewer, seven conditional natural-number lemmas (three classes, large cases, grid, extension, triples remain, leftover and spare) and an averaging statement (cheap colour) under a nonempty finite list and total budget assumption. The axiom reports show propext and Quot.sound, with Classical.choice in four lemmas. No incidence geometry, edge colouring, random reservation, guard construction, exhaustive case tables or main theorem is formally verified by Lean. The manuscript preparation did not rerun heavy computation. 
\section{Sources and limitations}
The pinned Brimkov v1, dated 1 November 2026, is the target; its source definitions and Conjecture 1 were verified by the earlier author and reviewer. The mathematical tools include Szemerédi--Trotter~\cite{st}, Kahn~\cite{kahn}, Ungar~\cite{ungar}, Han~\cite{han}, and the classical projective Sylvester--Gallai and Melchior inequalities. Their hypotheses are used as stated in the proof.
 
The earlier novelty screen left one indexed citation unidentified. The independent review traced it to Ankan Sadhu~\cite{sadhu}, whose Section 4.3 cites Brimkov Theorem 6(ii) and discusses hardness of small guard counts relative to $w$; that construction does not settle Conjecture 1. This resolves the specific citation gap, not a global priority search. Individual short lemmas may overlap earlier work. The main result is a finite-exception theorem with no effective threshold supplied, not a proof of Conjecture 1 for every size; there may be untested intermediate sizes. 
 
\section*{Contribution disclosure}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. The research workflow used AI-assisted mathematical development, computational experiments, a separate automated mathematical audit and AI-assisted manuscript preparation. Independent human peer review and proof-assistant verification of the main theorem have not occurred.

\end{document}